%% file: c030_manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite classical records in two-qubit recovery: sharp sender thresholds and exact helper profiles},pdfauthor={Mark Gladden},pdfsubject={Finite-outcome quantum recovery research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\cav}{cav}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\id}{id}

\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\proj}[1]{\ket{#1}\bra{#1}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Ph}{\Phi^{+}}
\newcommand{\Bell}{\proj{\Phi^{+}}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\Dc}{\mathcal D}

\newcommand{\vcrit}{v_{\mathrm c}}
\newcommand{\eps}{\varepsilon}
\title{Finite classical records in two-qubit recovery:\\sharp sender thresholds and exact helper profiles}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
How many measurement outcomes must be announced to recover a Bell pair? We study two separate classical records in a finite-dimensional recovery architecture: a helper measures an accessible purification, a sender measures a qubit carrying a copied computational index, and a receiver applies a deterministic channel. The reference remains isolated. For every known conditional two-qubit state, three sender outcomes attain the unrestricted finite-outcome optimum. This count is sharp: a full-rank source with a maximally mixed reference has binary-sender optimum $1/2$ and ternary optimum $71/140$. Its exact visibility-dependent profile follows from a complete attaining protocol and a continuum bound against every binary measurement. For the helper, we determine the concurrence retained in a bounded number of announced, possibly mixed branches; the three-outcome bound holds for arbitrary positive effects. We then obtain an exact helper/sender outcome table for a known Bell component with an isotropic remainder. Classical partitions of the Bell eigenlabels attain the table, and every optimal binary helper effect in the interior isolates the dominant Bell component. Concurrence maximization and Bell recovery need not select the same helper measurement.
\end{abstract}
\vspace{0.6em}]

\begin{figure*}[tb]
\centering\includegraphics[width=0.98\textwidth]{operation_order.pdf}
\caption{Allowed operations and the two announced records. For a balanced source, an isometry $J$ on the original Bell partner $A_0$ prepares $LBE$ without acting on $R$ (Appendix~\ref{app:preparation}). Solid lines carry quantum systems; dashed arrows carry classical records. The helper record $g$ is available before the sender chooses its measurement. Every sender quantum output is discarded, and the receiver uses only $(g,\ell)$ and $B$. Private instrument arms do not enlarge either announced alphabet.}\label{fig:operations}
\end{figure*}

\section{Introduction}\label{sec:intro}
A measurement can reveal enough information to reverse noise while exporting only a small classical record. If several microscopic results are announced as one outcome, the receiver must correct their mixture. Supplying its hidden refinement changes the recovery task. We ask how the number of announced outcomes limits deterministic Bell recovery when two parties contribute different records.

The helper measures an accessible environment and sends a record to both the sender and receiver. The sender then measures a qubit whose computational index is correlated with an isolated reference, discards its quantum output, and sends a second record to the receiver. Only the receiver retains a quantum system on which to act. The two alphabet caps are separate: extra helper outcomes do not supply extra sender outcomes, and neither cap counts private Kraus arms. Figure~\ref{fig:operations} summarizes the operation order.

Three results organize the paper. First, three sender outcomes suffice for every known conditional two-qubit state in this copied-index architecture. A full-rank, balanced-reference family proves the count sharp: its best binary return is $1/2$, whereas three outcomes attain $71/140$. Second, we determine the full finite-outcome concurrence profile of a helper, including an upper bound for three arbitrary positive effects. Third, these tools give an exact two-record recovery table for a Bell component with an isotropic remainder, together with rigidity of every optimal binary helper effect. The concurrence and recovery objectives are distinct; the last result needs a tighter binary bound than concurrence alone provides.

The environmental-measurement and conditional-recovery framework is established by Gregoratti and Werner~\cite{gregoratti2002}. The purification/ensemble correspondence of Hughston, Jozsa, and Wootters~\cite{hjw1993}, and the concurrence formulas of Wootters and Laustsen, Verstraete, and van Enk~\cite{wootters1998,laustsen2003}, supply basic tools. Buscemi, Chiribella, and D'Ariano identify classical environmental information as a correction resource~\cite{buscemi2005}; here the resource is a one-use alphabet cap. In environment-assisted distillation, rank-one refinement can be justified by communicating the refined index~\cite{buscemidatta2013}. With a fixed helper cap, that extra record is unavailable, and the announced conditional states may remain mixed.

General receiver channels are essential. Nonunitary deterministic improvement of singlet fraction~\cite{badziag2000}, recovery semidefinite programs~\cite{fletcher2007}, and their conditional-min-entropy interpretation~\cite{konig2009} are established. Verstraete and Verschelde's deterministic filtering method retains a product-state fallback~\cite{verstraete2003}. We use that method with an explicit physical sender implementation, then separately prove the obstruction against every binary sender. The filtering optimum alone does not establish an outcome threshold.

There are also close geometric precedents. Scalar measurement constructions occur in discord optimization~\cite{shi2012}, and strict three-versus-two-outcome separations occur in steering~\cite{nguyen2020}. Wall's environmental-recovery model has a scalar concave-envelope characterization for a measured auxiliary qubit and a retained four-dimensional matched-label system~\cite[Proposition~3]{wall2026}. Here the copied qubit is measured and the receiver qubit is retained. Receiver correction removes the entire sender azimuth, enabling the three-effect completion below. The relevant comparison is between these operation classes and completeness constructions; the envelope method and general nonprojective advantages are precedents.

Partial environmental access~\cite{memarzadeh2011} and the distinction between assistance and collaboration~\cite{gourspekkens2006} further motivate stating the accessible systems and communication order explicitly. All optimizations here concern a known source in the specified one-way class. They do not assert asymptotic communication rates or a source-independent recovery policy.

\section{Source, operations, and objective}\label{sec:model}
\subsection{The copied-index source}
The reference $R$, sender $L$, and receiver $B$ are qubits. Define the mathematical isometry
\begin{equation}\label{eq:copy}
 V\ket{r,b}=\ket{r,r,b}_{RLB},\qquad r,b\in\{0,1\}.
\end{equation}
For a positive two-qubit operator $\rho=AA^\dagger$, a specified purification is
\begin{equation}\label{eq:purification}
 \ket{\Omega}=\sum_j VA\ket j\otimes\ket j_E.
\end{equation}
For a normalized source, $\tr\rho=1$. The helper has access to $E$ and measures a POVM with effects $H_g$. Its announced outcome $g$ leaves the unnormalized state $V\sigma_gV^\dagger$, where
\begin{equation}\label{eq:helper}
 \sigma_g=AQ_gA^\dagger,\qquad Q_g=H_g^{\mathsf T},
 \quad Q_g\succeq0,\quad\sum_gQ_g=I.
\end{equation}
The branch probability is $p_g=\tr\sigma_g$ for a normalized source; $\sigma_g$ already includes this weight. The transpose comes from the chosen purification convention. It is not a physical transpose operation. All effects are restricted to the populated purification support; zero padding is harmless.

Equation~\eqref{eq:copy} specifies a state, not a physical operation on $R$. The reference marginal of $V\rho V^\dagger$ is the diagonal matrix with entries $\sum_b\rho_{rb,rb}$. If these entries are $1/2$, the copied source is a normalized Choi state of a channel acting only on an original Bell partner $A_0$. The concrete families below satisfy this condition. Appendix~\ref{app:preparation} gives the preparation explicitly. Physical access to the purification is an assumption; reduced-channel tomography alone does not supply it. With full environmental access and arbitrary POVMs, changing the purification factor by an environmental isometry preserves the achievable decompositions and outcome caps. The frame fixes effect coordinates; restricting the accessible subsystem or measurements changes the problem.

\subsection{Two announced alphabets}
The helper acts first and sends $g$ to both $L$ and $B$. The sender then uses a $g$-dependent instrument, announces $\ell$, and discards every quantum output. Ancillas may be introduced locally in states initially uncorrelated with the source and the other parties; no additional shared entanglement is supplied. Because those outputs are discarded, only the sender effect $M_{\ell|g}$ matters. The receiver applies a completely positive trace-preserving (CPTP) map $\Dc_{g\ell}$ to $B$. There is no receiver-to-sender feedback, coherent sender-to-receiver transmission, or operation on $R$ during recovery.

For a sender effect $M$, write
\begin{equation}\label{eq:sendercontraction}
 [\Sc_M(\sigma)]_{rb,r'b'}
       =\sigma_{rb,r'b'}M_{r',r}.
\end{equation}
If $M=\proj u$, this is $(D_u\otimes I)\sigma(D_u^\dagger\otimes I)$ with $D_u=\diag(\overline{u_0},\overline{u_1})$. These are mathematical filters on the copied reference index, implemented physically at $L$.

Let $\Ph=(\ket{00}+\ket{11})/\sqrt2$. The unconditional Bell overlap is
\begin{equation}\label{eq:payoff}
 F=\sum_{g,\ell}\tr\!\left[
 \Bell(\id_R\otimes\Dc_{g\ell})
       (\Sc_{M_{\ell|g}}(\sigma_g))\right].
\end{equation}
No branch is postselected. A replacement channel on a failed filter is included with its full probability and all its Kraus arms. Define $F_{m,n}(\rho)$ as the optimum with at most $m$ helper outcomes and at most $n$ sender outcomes for each helper result. Zero effects are allowed. An outcome cap is an alphabet cardinality, not an average number of communicated bits. The sender may use the helper result before choosing its measurement.

For a known positive conditional state $\sigma$, let $G_n(\sigma)$ be the best sender/receiver payoff with at most $n$ sender outcomes, and set $G(\sigma)=\sup_{n<\infty}G_n(\sigma)$. These functions are homogeneous. The helper realization in \eqref{eq:helper} gives the equivalent nested optimization
\begin{equation}\label{eq:nested}
 F_{m,n}(\rho)=
 \max_{\substack{\sigma_1,\ldots,\sigma_m\succeq0\\
                  \sum_g\sigma_g=\rho}}\ \sum_{g=1}^mG_n(\sigma_g).
\end{equation}
Appendix~\ref{app:preparation} gives the converse realization of every such decomposition. Equation~\eqref{eq:nested} makes the adaptation explicit: the sender strategy may differ between helper branches, but its cap is $n$ on each branch.

\subsection{Receiver recovery and useful upper bounds}
For any positive, possibly unnormalized, $X$ on $RB$, the established receiver recovery SDP is
\begin{equation}\label{eq:receiver}
\begin{aligned}
 f_B(X)&=\max_{E\succeq0,\ \tr_R E=I_B/2}\tr(XE)\\
       &=\min_{Y=Y^\dagger,\ I_R\otimes Y\succeq X}\frac{\tr Y}{2}.
\end{aligned}
\end{equation}
Indeed, $E=(\id\otimes\Dc^\dagger)(\Bell)$, and the marginal constraint expresses trace preservation of $\Dc$~\cite{fletcher2007,konig2009}. Strict feasibility gives the primal--dual equality. We retain this normalization throughout: $F$ is Bell overlap, not the average fidelity for teleporting pure inputs.

Define homogeneous negativity by $N(X)=(\norm{X^{\Gamma}}_1-\tr X)/2$, with $\Gamma$ denoting partial transpose on $B$. A normalized Bell projector has $N=1/2$. For total source weight $\tau=\tr\rho$, negativity monotonicity~\cite{vidal2002} and the Bell bound give
\begin{equation}\label{eq:monotonebounds}
 F\leq\frac{\tau}{2}+\sum_g N(\sigma_g)
       \leq\frac{\tau+\sum_g C(\sigma_g)}2.
\end{equation}
Here $C$ denotes homogeneous two-qubit concurrence. A Bell projector has $C=1$. All numerical recovery profiles below use $\tau=1$. To justify using local monotonicity, refine the sender effects into rank-one effects for the upper bound. Their diagonal filters form a complete mathematical local instrument. Refinement can enlarge the available information, so it is used for bounds, not silently given to a capped protocol. Every achiever below obeys the original announced caps.

\section{A sharp sender-outcome threshold}\label{sec:sender}
First fix a known conditional state $\sigma$ and leave the helper silent. We analyze the branch optimization $G_n$ from \eqref{eq:nested}. The sender basis remains the copying basis throughout.

\begin{samepage}
\begin{theorem}[Three sender outcomes suffice]\label{thm:three}
For every positive two-qubit $\sigma$ in the copied-index representation, $G(\sigma)=G_3(\sigma)$. For any fixed finite helper measurement, three sender outcomes per announced helper result suffice for its known-source optimum.
\end{theorem}
\end{samepage}
\begin{proof}
Refining a finite sender POVM into rank-one effects cannot decrease its optimized payoff when the refined labels are available. This is legitimate for the unrestricted upper-bound problem; the final attaining POVM will respect the three-outcome cap.
A rank-one qubit effect has the form
\begin{equation}\label{eq:rankone}
 M(w,d,\phi)=w\begin{pmatrix}
 1+d&\sqrt{1-d^2}e^{i\phi}\\
 \sqrt{1-d^2}e^{-i\phi}&1-d
 \end{pmatrix},
\end{equation}
where $w\geq0$ and $-1\leq d\leq1$. Put $K_d=\diag(\sqrt{1+d},\sqrt{1-d})\otimes I_B$ and $h_\sigma(d)=f_B(K_d\sigma K_d)$. A diagonal phase on $R$ in the mathematical contraction can be absorbed into a receiver output unitary, using
\begin{equation}\label{eq:phasebridge}
 (U_R\otimes I)\ket{\Ph}=(I\otimes U_R^{\mathsf T})\ket{\Ph}.
\end{equation}
This changes no physical operation on $R$. The optimized contribution of \eqref{eq:rankone} is therefore $wh_\sigma(d)$, independently of $\phi$.

Completeness implies $\sum w=1$ and $\sum wd=0$, together with off-diagonal cancellation. Conversely, opposite-phase pairs implement every finite distribution of $d$ satisfying those two scalar constraints. It follows that
\begin{equation}\label{eq:envelope}
 G(\sigma)=\cav[h_\sigma](0)
  =\max_{\substack{\mu\in\mathcal P([-1,1])\\\int d\,d\mu=0}}
       \int h_\sigma(d)\,d\mu.
\end{equation}
Here $\mathcal P([-1,1])$ denotes probability measures on $[-1,1]$. The continuous function $h_\sigma$ has an attained optimal chord at zero. Two support points suffice. For $d_-<0<d_+$ their weights are
\begin{equation}\label{eq:weights}
 w_-={d_+\over d_+-d_-},\qquad
 w_+={-d_-\over d_+-d_-}.
\end{equation}
The scalar constraints alone do not complete a qubit POVM: the off-diagonal contributions must also cancel. Two effects require equal and opposite transverse Bloch contributions. Define their lengths $L_\pm=w_\pm\sqrt{1-d_\pm^2}$. Split the larger length into two effects of half its weight, at phases $\pm\theta$; retain the smaller at phase $\pi$, with $\cos\theta=L_{\rm small}/L_{\rm large}$. The three off-diagonal contributions sum to zero. Their diagonals and total payoff are unchanged. Thus the third announced outcome supplies phase cancellation without adding a third scalar support point. Equal nonzero lengths need two opposite phases; if both lengths vanish, use the computational basis. If only one vanishes, the split works with $\theta=\pi/2$. Support only at $d=0$ uses an $X$ measurement. Thus at most three effects attain \eqref{eq:envelope}.
\end{proof}

The construction completes a scalar moment optimizer as a physical measurement. A two-point chord need not correspond to a binary POVM. Figure~\ref{fig:mechanism} illustrates this distinction for the seed below. The resulting sender POVM may be nonprojective, and its choice depends on the known conditional state.

\subsection{A full-rank source that requires three outcomes}
In the copying basis $(00,01,10,11)$, let
\begin{equation}\label{eq:seed}
\begin{gathered}
 \sigma_*={1\over20}\begin{pmatrix}
 3&0&0&4\\0&7&0&0\\0&0&2&0\\4&0&0&8
 \end{pmatrix},\\
 \sigma_v=v\sigma_*+(1-v){I_4\over4}.
\end{gathered}
\end{equation}
The eigenvalues of $\sigma_*$ are $7/20$, $1/10$, and $(11\pm\sqrt{89})/40$, all positive. Its reference marginal is $I_R/2$, as is that of $\sigma_v$. The helper announces no information. The visibility $v\in[0,1]$ is separately known when a recovery is optimized. Write $F_n(v)=G_n(\sigma_v)$ for this silent-helper sender profile.

\begin{theorem}[Exact sender profile]\label{thm:senderprofile}
For the family \eqref{eq:seed}, the optimal complete-protocol payoffs are
\begin{equation}\label{eq:senderprofile}
\begin{aligned}
 F_1(v)&={1\over4}+{v\over40},\\
 F_2(v)&={1\over2},\\
 F_n(v)&={1\over2}+\max\!\left\{0,
 {22v^2+5v-25\over40(5+2v)}\right\},\quad n\geq3.
\end{aligned}
\end{equation}
In particular, the seed values are $(11/40,1/2,71/140)$. Three outcomes are universally sufficient and sometimes necessary.
\end{theorem}

At the seed, the gap is $1/140$. Strict separation occurs for
\begin{equation}\label{eq:threshold}
 v>\vcrit={5(\sqrt{89}-1)\over44}\simeq0.9584069468.
\end{equation}
This threshold is a parameter of the specified depolarizing mixture, not a measured apparatus tolerance.

For the three-outcome protocol, write
\begin{equation}\label{eq:bcw}
 b_v={5+2v\over20},\quad c_v={5-3v\over20},\quad w_v={v\over5}.
\end{equation}
Above \eqref{eq:threshold}, take $t=w_v/b_v=4v/(5+2v)$ and sender effects generated by
\begin{equation}\label{eq:attainer}
 u_+={1\over\sqrt2}\binom t1,\quad
 u_-={1\over\sqrt2}\binom t{-1},\quad
 u_0=\binom{\sqrt{1-t^2}}0.
\end{equation}
The rank-one effects $\proj{u_j}$ sum to $I_L$. They need not be projectors. The receiver uses identity, $Z$, and replacement by $\ket0$, respectively. Replacement is the complete channel with Kraus operators $\ket0\bra0$ and $\ket0\bra1$. The total payoff is
\begin{equation}\label{eq:filterpayoff}
 {1\over2}+tw_v-{b_vt^2+c_v\over2}.
\end{equation}
At $v=1$, $t=4/7$ and the fallback probability is $33/98$. That branch is retained. For $v\leq\vcrit$, sender $Z$ measurement and corresponding receiver preparation attain $1/2$.

The matching unrestricted upper bound is the copying-basis specialization of deterministic filtering/PPT methods~\cite{verstraete2003}; Appendix~\ref{app:xstate} supplies the bound and the physical attaining instrument. With no sender result, tracing $L$ dephases the copied $R$ index. The remaining commuting binary discrimination problem has exact payoff $1/4+v/40$.

The binary obstruction has four steps. Convexity of the optimized sum for $M,I-M$ reduces the upper bound to projectors. Phase absorption leaves one real imbalance. Matching receiver primal/dual solutions give its exact piecewise payoff. Finally, a polynomial-positivity certificate bounds that payoff by $1/2$ on the entire interval (Appendix~\ref{app:binarysender}). Affinity of each fixed protocol in the source extends the bound to every $\sigma_v$. The common computational strategy attains it.

\begin{figure*}[tb]
\centering\includegraphics[width=0.96\textwidth]{sender_profile.pdf}
\caption{Exact sender-outcome profile for the silent-helper family \eqref{eq:seed}. Left: complete-protocol Bell overlap. The three-outcome curve is close to the binary curve and exceeds it only near $v=1$. Right: the exact gain over $1/2$, with its onset at $\vcrit$ and seed value $1/140$. The curves are evaluations of \eqref{eq:senderprofile}, not fitted data or experimental noise tolerances.}\label{fig:sender}
\end{figure*}

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{sender_geometry.pdf}
\caption{Scalar geometry of the seed $\sigma_*$. The optimal chord has contacts $d_-=-33/65$ and $d_+=1$, with total weights $65/98$ and $33/98$. Its value at zero is $71/140$. The interior contact is realized by the two opposite-phase coherent effects in \eqref{eq:attainer}; the endpoint is the counted fallback. A binary projective measurement instead requires equally weighted opposite imbalances. The plot evaluates the receiver formula in Appendix~\ref{app:binarysender}; the proofs establish optimality.}\label{fig:mechanism}
\end{figure}

\section{Concurrence with a coarse helper record}\label{sec:concurrence}
This section treats the helper's announced alphabet. It applies to any positive two-qubit $\rho$, independently of whether a subsequent recovery attains a concurrence-based Bell bound. We use $C(X)=\tr X\,C(X/\tr X)$ for $X\ne0$, and $C(0)=0$.

Choose $\rho=AA^\dagger$ with four columns, padding with zeros. With $\sigma_y$ the Pauli matrix, form the symmetric preconcurrence matrix
\begin{equation}\label{eq:preconcurrence}
 T=A^{\mathsf T}(\sigma_y\otimes\sigma_y)A.
\end{equation}
Let its singular values be $\lambda_1\geq\lambda_2\geq\lambda_3\geq\lambda_4\geq0$. Define
\begin{equation}\label{eq:cmdefinition}
 C_m(\rho)=\max_{\substack{\rho=\sum_{g=1}^m\sigma_g\\\sigma_g\succeq0}}
                 \sum_{g=1}^m C(\sigma_g).
\end{equation}
By purification-based ensemble realization~\cite{hjw1993}, this is exactly the concurrence retained after at most $m$ announced helper outcomes. A coarse $\sigma_g$ may be mixed. Its hidden pure-state refinement is unavailable downstream.

\begin{theorem}[Finite coarse-concurrence profile]\label{thm:concurrence}
For every positive two-qubit operator,
\begin{equation}\label{eq:concurrenceprofile}
\begin{aligned}
 C_1&=\max(0,\lambda_1-\lambda_2-\lambda_3-\lambda_4),\\
 C_2&=\lambda_1+\lambda_2-\lambda_3+\lambda_4,\\
 C_3&=\lambda_1+\lambda_2+\lambda_3-\lambda_4,\\
 C_m&=\lambda_1+\lambda_2+\lambda_3+\lambda_4,\quad m\geq4.
\end{aligned}
\end{equation}
\end{theorem}
The first and last expressions are the established concurrence and concurrence-of-assistance formulas~\cite{wootters1998,laustsen2003}. Appendix~\ref{app:binaryconcurrence} proves the binary expression using Thompson's signed-diagonal inequality~\cite{thompson1977,kennedy2017}. The essential ternary step is an upper bound for arbitrary effects, stated next. Exhibiting a projective achiever alone would not establish it: extremal POVMs with three outcomes need not be projective~\cite{dariano2005}.

Let $\Phi^\pm$ and $\Psi^\pm$ be the standard Bell vectors:
\[
 \Phi^\pm=\frac{\ket{00}\pm\ket{11}}{\sqrt2},\qquad
 \Psi^\pm=\frac{\ket{01}\pm\ket{10}}{\sqrt2}.
\]
Choose $\mathcal M=(i\Phi^+,\Phi^-,\Psi^+,i\Psi^-)$ as a magic-basis matrix. Then
\begin{equation}\label{eq:magic}
 \mathcal M^{\mathsf T}(\sigma_y\otimes\sigma_y)\mathcal M=I.
\end{equation}
For a normalized vector $\mathcal Mz$, concurrence is $|z^{\mathsf T}z|$~\cite{wootters1998}. It equals one exactly when $z$ is real up to a common phase. This is the real-vector property used in the witness argument below.

\begin{lemma}[Three-effect identity partition]\label{lem:partition}
If $Q_1,Q_2,Q_3\succeq0$ and $\sum_gQ_g=I_4$, then
\begin{equation}\label{eq:identitypartition}
 \sum_{g=1}^3C(Q_g)\leq2.
\end{equation}
\end{lemma}
\begin{proof}
Use the established concurrence witness representation recorded in Eq.~(12) of Brand\~ao~\cite{brandao2005}, where it is attributed to Verstraete's 2002 thesis. For positive $X$,
\begin{equation}\label{eq:witness}
\begin{gathered}
 C(X)=\max\{0,\sup_{\det D=1}-\tr(W_DX)\},\\
 W_D=(\proj{D})^\Gamma,
\end{gathered}
\end{equation}
where $\ket D=(D\otimes I)(\ket{00}+\ket{11})$. A singular-value decomposition makes $W_D$ locally unitarily equivalent to
\begin{equation}\label{eq:wt}
 W_t=\begin{pmatrix}
 t&0&0&0\\0&0&1&0\\0&1&0&0\\0&0&0&t^{-1}
 \end{pmatrix},\qquad t>0.
\end{equation}
Its unique negative eigenvalue is $-1$ and its negative eigenvector is maximally entangled.

Suppose all three concurrences are positive and choose arbitrarily near-optimal witnesses. In a magic basis their three negative Bell vectors can be chosen real. There is a real unit vector orthogonal to all three; its physical vector $\phi$ is maximally entangled. Let $Z_\phi=I-2\proj\phi$, so $\tr Z_\phi=2$. This common Hermitian majorant need not be positive. We claim $Z_\phi+W_D\succeq0$ for each witness.

In the local frame \eqref{eq:wt}, orthogonality to the antisymmetric negative vector writes $\phi=(\alpha,\beta,\beta,\delta)^{\mathsf T}$. Maximal entanglement gives $|\alpha|=|\delta|$ and $2(|\alpha|^2+|\beta|^2)=1$. For $K=I+W_t$,
\begin{equation}\label{eq:pseudoinverse}
 \bra\phi K^+\ket\phi
 ={ |\alpha|^2\over1+t}
  +{ |\delta|^2\over1+t^{-1}}+|\beta|^2={1\over2}.
\end{equation}
The vector $\phi$ lies in the range of $K$, so the rank-one downdate criterion yields $K-2\proj\phi\succeq0$. Thus $-\tr(W_gQ_g)\leq\tr(Z_\phi Q_g)$. Sum and take the witness approximation error to zero.

If at most two branches have positive concurrence, use instead the positive projector onto the span of their negative Bell vectors. Its trace is at most two and it dominates each $-W_g$; its positivity controls the inactive effects. This avoids applying the indefinite $Z_\phi$ to an inactive branch. Two orthogonal Bell singleton effects and their rank-two complement attain equality.
\end{proof}

\begin{proof}[Proof of the ternary expression in Theorem~\ref{thm:concurrence}]
Takagi coordinates make $T=\Lambda=\diag(\lambda_i)$. Write $\Lambda=\Delta+tI$, where $t=\lambda_4$ and $\Delta\succeq0$. Factor any three effects as $Q_g=B_gB_g^\dagger$, so $\sum_g B_gB_g^\dagger=I$. Their preconcurrence matrices are $B_g^{\mathsf T}\Lambda B_g$.

For a symmetric matrix $S$ with singular values $s_i$, set $c(S)=\max(0,s_1-\sum_{i>1}s_i)$. Mirsky's singular-value inequality implies
\begin{equation}\label{eq:lipschitz}
 |c(S)-c(T')|\leq\norm{S-T'}_* ,
\end{equation}
where $\norm{\cdot}_*$ is the nuclear norm~\cite{mirsky1960}. To apply Lemma~\ref{lem:partition}, introduce the auxiliary two-qubit operators $\widehat Q_g=\mathcal M B_gB_g^\dagger\mathcal M^\dagger$. They sum to $I$. By \eqref{eq:magic}, their factor matrices $\mathcal M B_g$ have preconcurrence matrices $B_g^{\mathsf T}B_g$, so $\sum_g c(B_g^{\mathsf T}B_g)\leq2$. This identifies an auxiliary partition; it does not assume concurrence is invariant under an arbitrary Takagi rotation. Hence
\begin{align}
 \sum_g c(B_g^{\mathsf T}\Lambda B_g)
 &\leq 2t+\sum_g\norm{B_g^{\mathsf T}\Delta B_g}_*\nonumber\\
 &\leq2t+\sum_g\tr(B_g^\dagger\Delta B_g)\nonumber\\
 &=2t+\tr\Delta=\sum_i\lambda_i-2\lambda_4.
 \label{eq:ternarylift}
\end{align}
The second inequality is the Schatten H\"older inequality. The Takagi effects $\proj{e_1}$, $\proj{e_2}$, and $\proj{e_3}+\proj{e_4}$ attain the bound: their concurrences are $\lambda_1$, $\lambda_2$, and $\lambda_3-\lambda_4$. The argument includes zero singular values and rank-deficient states.
\end{proof}

The third outcome adds $2(\lambda_3-\lambda_4)$ concurrence; the fourth adds $2\lambda_4$. These increments describe the concurrence objective only. At $\rho=I_4/4$ the profile is $(0,1/2,1/2,1)$, while the optimized Bell-recovery profile with an adaptive sender is $(1/2,5/8,3/4,1)$. Section~\ref{sec:isotropic} proves the latter. In particular, the binary concurrence ceiling is $(1+C_2)/2=3/4$, strictly above the actual recovery value $5/8$. The binary operational problem therefore needs a tighter bound; the ternary concurrence ceiling is attained.

\section{An exact helper/sender table}\label{sec:isotropic}
Let $\phi$ be a known maximally entangled two-qubit vector, $\Pi=\proj\phi$, and
\begin{equation}\label{eq:isotropic}
\begin{gathered}
 \rho_q=q\Pi+b(I-\Pi)=bI+a\Pi,\\
 b={1-q\over3},\quad a=q-b,\quad {1\over4}\leq q\leq1.
\end{gathered}
\end{equation}
Use the specified purification \eqref{eq:purification}. The canonical choice is $\phi=\Ph$ and four Bell columns of probabilities $(q,b,b,b)$. A known maximally entangled direction is $(I\otimes U)\Ph$ and is handled by receiver-side frames; no reference rotation is needed.

\begin{theorem}[Complete isotropic-family profile]\label{thm:isotropic}
For the source \eqref{eq:isotropic}, $F_{m,n}(\rho_q)$ has the values in Table~\ref{tab:profile}. Two sender outcomes per helper result attain every unrestricted-sender entry. Classical partitions of the Bell eigenlabels attain the same values as arbitrary helper POVMs.
\end{theorem}

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}c c c@{}}
\toprule
Helper cap $m$ & Sender cap $n=1$ & Sender cap $n\geq2$\\
\midrule
1 & $(1+2q)/6$ & $\max(1/2,q)$\\
2 & $1/2$ & $(1+q)/2$\\
3 & $1/2$ & $(2+q)/3$\\
$\geq4$ & $1/2$ & $1$\\
\bottomrule
\end{tabular}
\caption{Exact unconditional Bell overlap for the known Bell-spike family. The right column is also optimal with any finite number of sender outcomes. Helper and sender caps are separate resources.}\label{tab:profile}
\end{table}

\subsection{Binary helper: bound and complete protocol}
For any normalized two-qubit $\psi$, consider $\rho=bI+a\proj\psi$ with the same spectrum. With the square-root factor, the sum
\begin{equation}\label{eq:binaryN}
\begin{aligned}
 \mathcal N_\rho(Q)={}&N(\sqrt\rho Q\sqrt\rho)\\
       &+N(\sqrt\rho(I-Q)\sqrt\rho)
\end{aligned}
\end{equation}
is convex on $0\preceq Q\preceq I$. Spectral threshold decomposition reduces an upper bound to projectors of all ranks. If $P$ has rank $1\leq r\leq4$ and $t=\bra\psi P\ket\psi$, the spectrum of $P\rho P$ on $\ran P$, including zeros, is
\begin{equation}\label{eq:compression}
 b+at,\underbrace{b,\ldots,b}_{r-1}.
\end{equation}
The operators $P\rho P$ and $\sqrt\rho P\sqrt\rho$ have the same nonzero spectrum, by the $XX^\dagger$/$X^\dagger X$ correspondence. Rank zero is treated separately below. The formula includes $q=1$, where $b=0$.

The fixed-spectrum maximum-negativity theorem of Verstraete and coauthors~\cite{verstraete2002spectrum} states, in our homogeneous normalization, that an operator of eigenvalues $\ell_1\geq\cdots\geq\ell_4$ has
\begin{equation}\label{eq:spectralN}
 N\leq {\left[\sqrt{(\ell_1-\ell_3)^2+(\ell_2-\ell_4)^2}
                   -\ell_2-\ell_4\right]_+\over2}.
\end{equation}
Their convention uses twice our negativity. We use this established theorem as an ingredient.

For a singleton and its rank-three complement, \eqref{eq:compression}--\eqref{eq:spectralN} give
\begin{equation}\label{eq:b13}
 \mathcal N_\rho(P)\leq {at+\sqrt{a^2(1-t)^2+b^2}\over2}\leq{q\over2}.
\end{equation}
For a rank-two split, convexity in $t$ gives
\begin{equation}\label{eq:b22}
 \mathcal N_\rho(P)\leq{\sqrt{q^2+b^2}+(\sqrt2-2)b\over2}< {q\over2}
 \quad(b>0).
\end{equation}
Ranks zero and four give $\mathcal N_\rho(P)\leq\max(0,(q-3b)/2)\leq q/2$. Thus every binary effect, every admitted sender, and every receiver channel obey $F\leq(1+q)/2$.

For $\psi=\Ph$, the helper announces the dominant Bell label or its complement. On the singleton, sender $X$ measurement with recorded sign and receiver $Z$ correction return a Bell pair. On the complement, sender $Z$ measurement and replacement at $B$ give Bell overlap $1/2$. The total is
\begin{equation}\label{eq:binaryattainment}
 q+\frac{3b}{2}=\frac{1+q}{2}.
\end{equation}
The complement is a genuine mixed outcome; its three hidden eigenlabels are never exported.

\subsection{The other entries}
With one helper outcome, $N(\rho_q)=\max(0,q-1/2)$. Equation~\eqref{eq:monotonebounds} gives $F\leq\max(1/2,q)$, attained by sender $Z$ with replacement or sender $X$ with Bell correction. With three helper outcomes, the preconcurrence singular values are $(q,b,b,b)$. Theorem~\ref{thm:concurrence} gives $C_3=q+b$, hence
\begin{equation}\label{eq:ternarybell}
 F_{3,n}\leq\frac{1+q+b}{2}=1-b.
\end{equation}
Resolve the dominant Bell label and one other label, leaving the remaining pair as a single outcome. Correct the singleton branches and use the counted $Z$-measurement fallback on the pair. The payoff is $q+b+(2b)/2=1-b$. Four Bell outcomes permit perfect return. These upper bounds allow unrestricted sender instruments, and each achiever needs only two sender outcomes.

If $n=1$, every trace-preserving sender operation followed by discarding $L$ leaves $RB$ dephased on $R$. Each helper-conditioned output is separable, so $F\leq1/2$. Without a helper record, the two diagonal receiver states have commuting difference, and the binary discrimination success probability is $q+b$. Bell overlap is half that probability, $(q+b)/2=(1+2q)/6$. With two helper outcomes, announce Bell bit-flip parity: $\{\Phi^+,\Phi^-\}$ or $\{\Psi^+,\Psi^-\}$. The receiver's $Z$ result and the parity identify the copied reference bit and attain $1/2$, without a sender record. This completes Table~\ref{tab:profile}.

\subsection{Every optimal binary effect isolates the Bell ray}
\begin{theorem}[Binary-helper rigidity]\label{thm:rigidity}
For $1/4<q<1$ and $n\geq2$, every transposed helper effect $Q=H^{\mathsf T}$ attaining $F_{2,n}(\rho_q)=(1+q)/2$ is $\Pi$ or $I-\Pi$ in the square-root purification frame. The physical effect is therefore $H=\Pi^{\mathsf T}$ or $I-\Pi^{\mathsf T}$. This includes arbitrary unsharp binary effects and any finite number of sender outcomes. It characterizes effects, not unique devices or recovery channels.
\end{theorem}
\begin{proof}
Here $a,b>0$. Equality in the final inequality of \eqref{eq:b13} requires $t=1$, because the squared slack in $\sqrt{x^2+b^2}\leq x+b$ is $2xb$, with $x=a(1-t)$. Rank-two splits have the strict gap \eqref{eq:b22}; ranks zero and four are also strict. The only optimal projectors are therefore $\Pi$ and $I-\Pi$.

The threshold decomposition of an arbitrary effect $Q$ is a convex combination of nested spectral projectors, possibly including $0$ and $I$. If $\mathcal N_\rho(Q)=q/2$, convexity forces every positive-weight projector to be optimal. But $\Pi$ and $I-\Pi$ are not nested, and the endpoints are strictly suboptimal. All weight must therefore lie on one of the two optimal projectors. Attaining the Bell ceiling also requires attaining this negativity ceiling, proving the claim.
\end{proof}
For another square factor $A=\sqrt\rho U$, the optimal transposed effect in the $A$-column frame is $U^\dagger\Pi U$ or its complement; the physical effect is its transpose. In the Bell-column purification this is the dominant-label singleton.

The restrictions on $q$ matter: at $q=1/4$ there is no unique dominant direction, and at $q=1$ the purification support collapses. Appendix~\ref{app:rigidity} gives the retained quantitative result for approximately optimal \emph{projective} helpers. No quantitative unsharp-effect stability theorem is asserted.

\section{Interpretation and boundaries}\label{sec:discussion}
The sharp sender threshold and the helper profiles answer related but distinct questions. The sender bound uses the geometry of a scalar concave envelope and a phase completion that respects the physical copied-index source. The helper concurrence bound instead controls mixed conditional states produced by arbitrary effects. Their connection is operational only when the entanglement bound is accompanied by a complete recovery attaining it.

The choice of entanglement objective also matters in assistance and decoupling problems, as analyzed by Pollock, Wang, and Chitambar~\cite{pollock2021}. Here the distinction can be made within one source and one announced alphabet.

For example, at $I_4/4$, the rank-two helper $P=\Bell+\proj{01}$ and its complement maximize binary coarse concurrence, with $C_2=1/2$. Yet every rank-two projective split has Bell payoff at most
\begin{equation}\label{eq:wrongobjective}
 \frac12+\frac{\sqrt2-1}{4}<\frac58.
\end{equation}
The Bell-optimal singleton/complement split has smaller total concurrence, $1/4$. This concurrence-maximizing helper is therefore suboptimal for Bell recovery; maximizing concurrence does not by itself solve the operational problem. The spectral step in \eqref{eq:wrongobjective} is a direct specialization of the established maximum-negativity theorem~\cite{verstraete2002spectrum}.

An ordinary spectrum alone also does not determine the recovery value. At $q=5/8$, $b=1/8$, replacing the dominant Bell vector by $\ket{+0}$ preserves the spectrum and the balanced copied-reference populations. Its preconcurrence singular values are $(\sqrt{qb},\sqrt{qb},b,b)$. The binary formula yields
\begin{equation}\label{eq:productspike}
\begin{aligned}
 \sup_n F_{2,n}(\rho_{\rm prod})&\leq\frac12+\frac{\sqrt5}{8}\\
 &<\frac{13}{16}=F_{2,2}(\rho_{\rm Bell}).
\end{aligned}
\end{equation}
This is a strict upper-bound comparison, not an exact product-spike optimum.

The table concerns full access to a purification in a known Bell frame. Its Bell-label partitions for $m\geq2$ are independent of $q$ and attain the lower-endpoint value on a known interval of $q$. An unknown frame or restricted environmental access is a different problem. In particular, the same word \emph{classical} can refer to different accessible records: Bell eigenlabels here and physical weak-gate phase signs in the earlier source family.

The companion's deferred-findings note preserves those earlier access comparisons, the distinct nonuniform weak-gate optimization, and calibration/steering results. The original arbitrary-sender/arbitrary-CPTP pointwise $0.77$ problem remains unresolved and is not settled by the isotropic table. The present conclusions are exact statements about the specified finite-dimensional model; the visibility threshold is not an apparatus error tolerance.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{objective_comparison.pdf}
\caption{A concurrence ceiling can be strict. At $\rho=I_4/4$, the helper optimum $C_m$ gives the Bell upper bound $(1+C_m)/2$ (open squares), while exact recovery with two adaptive sender outcomes gives $F_{m,2}$ (filled circles). The binary-helper gap is $1/8$; the other displayed ceilings are attained. Values follow from Theorems~\ref{thm:concurrence} and~\ref{thm:isotropic}.}\label{fig:objectives}
\end{figure}

\section{Formal and computational evidence}\label{sec:verification}
The analytic proofs in this article are the basis of its mathematical claims. A supplied formal companion additionally records accepted Lean evidence for selected finite-operation sender results: receiver/effect and physical sender bridges, three-outcome attainment, and the silent-helper noisy profile \eqref{eq:senderprofile}, including its preparation and counted fallback. The accepted DRE7 endpoint comprises 32 modules: 31 mathematical modules and one validation module. Its scope is the selected finite sender/receiver, copying-$Z$, actual-$A_0$-only preparation and physical-attainer interfaces; the companion's verification map lists their precise hypotheses.

The finite helper-concurrence formulas, isotropic recovery table, exact binary-helper rigidity, and projective near-optimality estimate have analytic proofs here. These claims were outside the earlier DRE7 formal acceptance. The update below records later local checks.

The companion preserves the accepted sources, historical build and axiom-audit records, and source/configuration bytes. A complete portable Lean build, including an accepted lakefile binding and all external dependencies, has not been established. The returned AI assessment's symbolic and finite-dimensional numerical checks corroborate the formulas and attaining instruments; sampled checks do not prove universal bounds or equality classifications. The research archive also preserves the check scripts and exact-formula figure sources.

\paragraph{Lean coverage update.} Subsequent local Lean checks verify Theorems~\ref{thm:three} and~\ref{thm:senderprofile} on sender sufficiency and the exact visibility profile. A separate checked package verifies Theorem~\ref{thm:concurrence} and Lemma~\ref{lem:partition} for the coarse-concurrence profile and the identity-partition bound. The isotropic recovery table and binary-helper rigidity remain analytic results outside these selected checks. These checks were performed locally. No hosted verification is claimed for this coverage update.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden directed this research through EQP AI, including the research program, prototype workflow, candidate and pipeline oversight, and continuation and publication decisions. AI systems contributed substantively to research development, derivations and proof drafts, computational and verification assistance, literature comparison, criticism, and manuscript drafting. These statements do not attribute personal execution of every proof, computation, or formalization to Gladden.

The retained program used internal AI criticism, repair, and scoped formalization. This revision adds an independent AI scientific assessment, literature comparison, and editorial clarification; these activities are distinct from external human peer review. No new theorem, stronger bound, or expanded formal acceptance is incorporated. The companion separates the assessment, applied changes, direct checks, deferred findings, and open questions.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited where their results enter, and the contributors to Lean and mathlib. Citation implies no external participation or endorsement. EQP AI supported research direction and prototype development.

The research archive contains the revised editable manuscript, assessment and change log, figure/check code, source/version index, claim-to-source map, deferred-findings note, unchanged cumulative scientific archive, and supplied formal-evidence companion. The research archive retains the 18 supplied comparison full texts and six additional primary texts identified in the assessment, with original URLs, versions, and file hashes. The source index distinguishes the assessment's reading scopes from subsequent local file-preservation checks and lists the remaining original-source access limits.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}
\bigskip
\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}

%% file: appendices.tex
\section{Preparing the copied source without touching the reference}\label{app:preparation}
Let $\omega=V\rho V^\dagger$ be normalized and have $\omega_R=I_R/2$. A factorization $\omega=\sum_j\proj{c_j}$ produces Kraus operators from an original Bell partner $A_0$ to $LB$ by
\begin{equation}\label{eq:generalprep}
 K_j\ket r=\sqrt2\sum_{\ell,b}(c_j)_{r\ell b}\ket{\ell,b}.
\end{equation}
The marginal identity gives $\sum_jK_j^\dagger K_j=I_{A_0}$, and
$(\id_R\otimes\mathcal K)(\Bell_{RA_0})=\omega$ for $\mathcal K(X)=\sum_jK_jXK_j^\dagger$.
For a pure specified source $\ket\Omega_{RLBE}$, the same reshaping gives an isometry from $A_0$ to $LBE$. Thus \eqref{eq:copy} never requires a physical copying operation on an unknown reference.

For the seed \eqref{eq:seed}, an explicit four-arm preparation is
\begin{align}
 K_0&=\sqrt{\frac3{10}}\ket{00}\bra0
        +\frac43\sqrt{\frac3{10}}\ket{11}\bra1,&
 K_1&=\sqrt{\frac7{10}}\ket{01}\bra0,\nonumber\\
 K_2&=\sqrt{\frac15}\ket{10}\bra1,&
 K_3&=\sqrt{\frac4{15}}\ket{11}\bra1.\label{eq:seedkraus}
\end{align}
The squared input-$0$ amplitudes sum to $3/10+7/10=1$ and the squared input-$1$ amplitudes to $8/15+1/5+4/15=1$. The output vectors in each arm are orthogonal for the two inputs. The corresponding Choi entries are $3/20,7/20,1/10,2/5$ and the $00$--$11$ coherence is $1/5$, as required.

White-source Kraus operators are $W_{rb}=\ket{r,b}\bra r/\sqrt2$. The eight arms $\sqrt vK_j$ and $\sqrt{1-v}W_{rb}$ prepare $V\sigma_vV^\dagger$. Their internal arm labels are summed, not exposed as a helper record. This is the actual $A_0$-only preparation used in the accepted noisy-control representation.

For the Bell-spike family, an explicit pure source is
\begin{equation}\label{eq:bellprep}
 \ket{\Omega_q}=\sum_{j=0}^3\sqrt{p_j}\,V\ket{B_j}\otimes\ket j_E,
 \qquad (p_0,p_1,p_2,p_3)=(q,b,b,b),
\end{equation}
where $B_j=(I\otimes P_j)\Ph$ for $P_j=I,Z,X,XZ$. The marginal on $R$ is $I/2$, so the reshaping in \eqref{eq:generalprep} is an isometry. Known rotations of the Bell direction act on $B$ and commute with $V$.

For completeness, the converse in the helper decomposition is elementary. If $\rho=\sum_g\sigma_g$ and $\sigma_g\succeq0$, then every $\sigma_g$ is supported on $\operatorname{supp}\rho$. With $A=\sqrt\rho$ on that support, set $Q_g=\rho^{-1/2}\sigma_g\rho^{-1/2}$. These effects are positive and sum to the support identity, and \eqref{eq:helper} reconstructs $\sigma_g$. Extra null-support effects can be assigned without changing a state. This supplies the finite coarse-branch application of the ensemble correspondence~\cite{hjw1993} directly.

\section{The copying-basis X-state recovery formula}\label{app:xstate}
Consider the positive operator
\begin{equation}\label{eq:xstate}
 X=\begin{pmatrix}
 a_0&0&0&w\\
 0&b_0&z&0\\
 0&\overline z&c_0&0\\
 \overline w&0&0&d_0
 \end{pmatrix}
\end{equation}
in the \emph{physical copying basis}. Define
\begin{equation}\label{eq:xgain}
 \mathcal Q(x;r,s)=
 \begin{cases}
 0,&x^2\leq rs,\\
 (x^2-rs)/(2\max(r,s)),&\sqrt{rs}<x<\max(r,s),\\
 x-(r+s)/2,&x\geq\max(r,s).
 \end{cases}
\end{equation}
At degenerate zero denominators use the applicable continuous branch. The retained exact formula is
\begin{equation}\label{eq:xoptimum}
 G(X)=\frac{\tr X}{2}
       +\max\{\mathcal Q(|w|;b_0,c_0),\mathcal Q(|z|;a_0,d_0)\}.
\end{equation}
This is a specialization of deterministic filtering and PPT optimization~\cite{verstraete2003}, with an explicit physical sender implementation.

To prove the upper bound, rank-one-refine a sender instrument. Its mathematical filters $D_j$ and receiver Kraus operators $K_{jk}$ define a separable trace-preserving map $\Lambda$ with Kraus operators $D_j\otimes K_{jk}$. Let $E=\Lambda^\dagger(\Bell)$. Then $E\succeq0$, while $\Lambda^\Gamma$ is again CP and trace preserving. Since $(\Bell)^\Gamma=\mathrm{Swap}/2\preceq I/2$, one has $E^\Gamma\preceq I/2$. Set
\begin{equation}\label{eq:pptrelax}
 T=I/2-E^\Gamma\succeq0,\qquad T^\Gamma=I/2-E\preceq I/2.
\end{equation}
In particular each diagonal entry of $T$ belongs to $[0,1/2]$, and the payoff is
\begin{equation}\label{eq:pptgain}
 F=\frac{\tr X}{2}-\tr(X^\Gamma T).
\end{equation}

Suppose $|w|^2>b_0c_0$. Positivity of $X$ gives $|w|^2\leq a_0d_0$ and $|z|^2\leq b_0c_0$, so the other block of $X^\Gamma$ is positive. Its contribution to \eqref{eq:pptgain} can be discarded for an upper bound. If $B=T_{11}$ and $C=T_{22}$ (indices $0,1,2,3$), positivity gives
\begin{equation}\label{eq:pptblock}
 \tr(X^\Gamma T)\geq b_0B+c_0C-2|w|\sqrt{BC},
 \qquad 0\leq B,C\leq\frac12.
\end{equation}
With $B=r^2/2$, $C=s^2/2$, the gain is at most
$\max_{r,s\in[0,1]}\{|w|rs-(b_0r^2+c_0s^2)/2\}=\mathcal Q(|w|;b_0,c_0)$.
The other active block gives the second term in \eqref{eq:xoptimum}. Both blocks cannot be strictly active, because positivity would imply the contradictory chain
$|w|^2>b_0c_0\geq|z|^2>a_0d_0\geq|w|^2$.
If neither is active, $X^\Gamma\succeq0$ and $F\leq\tr X/2$.

For attainment, remove the phase of $w$ by a receiver unitary and choose optimizing $r,s\in[0,1]$. When the gain is positive, at least one is one. The sender vectors $(r,s)^{\mathsf T}/\sqrt2$ and $(r,-s)^{\mathsf T}/\sqrt2$, plus the one remaining nonzero computational failure vector, form a complete POVM. Receiver identity/$Z$ corrections act on the coherent branches; replacement by the copied computational bit acts on failure. Its total gain is exactly the quadratic expression above. A $B$-side bit flip treats an active $z$ block. When the gain is zero, sender $Z$ and replacement attain $\tr X/2$.

For \eqref{eq:seed}, $b_0=b_v\geq c_v$ and $|w|=w_v<b_v$, so the positive gain is $(w_v^2-b_vc_v)/(2b_v)$. The zero crossing is $22v^2+5v-25=0$, yielding \eqref{eq:threshold}. No canonical reference rotation may be used to apply \eqref{eq:xoptimum} to a state whose copying axis differs from the displayed basis.

The no-record equality can also be written directly. The remaining diagonal entries of $\sigma_v$ are $a_v=(5-2v)/20$ and $d_v=(5+3v)/20$. Since $a_v-c_v=d_v-b_v=v/20\geq0$, optimal discrimination after tracing $L$ gives
\begin{equation}\label{eq:norecordexplicit}
 F_1(v)=\frac{\max(a_v,c_v)+\max(b_v,d_v)}2
       =\frac{a_v+d_v}{2}=\frac14+\frac v{40}.
\end{equation}

\section{An exact bound against every binary sender}\label{app:binarysender}
The optimized binary payoff is
\begin{equation}\label{eq:binaryobjective}
 f_B(\Sc_M(\sigma_*))+f_B(\Sc_{I-M}(\sigma_*)),\qquad 0\preceq M\preceq I.
\end{equation}
It is convex in $M$. Its maximum is attained by a projector; ranks zero and two are the no-record case. A rank-one projector and its complement have scalar imbalances $d,-d$ and weights $1/2$. The phase is absorbed by the receiver, so their optimum is
\begin{equation}\label{eq:pd}
 P(d)=\frac{h_{\sigma_*}(d)+h_{\sigma_*}(-d)}2,\qquad 0\leq d\leq1.
\end{equation}
This includes arbitrary binary instruments with discarded outputs and arbitrary CPTP receiver recovery.

For $K_d\sigma_*K_d$, write its diagonal entries as $A,B,C,D$ and its $00$--$11$ coherence as $z\geq0$. A diagonal receiver dual $Y=\diag(u,v)$ is sufficient by the $Z_RZ_B$ symmetry, and its constraints are
\begin{equation}\label{eq:receiverdualbranch}
 u\geq\max(A,C),\qquad v\geq\max(B,D),\qquad (u-A)(v-D)\geq z^2.
\end{equation}
Set $U=u-A$, $V=v-D$, $U_0=\max(0,C-A)$, and $V_0=\max(0,B-D)$. For this seed at most one lower bound is positive. If both are at most $z$, the optimum has $U=V=z$. Otherwise saturate the active lower bound and take the other variable to be $z^2$ divided by it. These dual bounds are exact: the first case is attained by $E=\Bell$, while for $V_0>z$ a matching effect has nonzero entries
\begin{equation}\label{eq:effectmatch}
 E_{00}=\frac12,\quad E_{33}=\frac{z^2}{2V_0^2},\quad
 E_{11}=\frac12-\frac{z^2}{2V_0^2},\quad E_{03}=E_{30}=\frac{z}{2V_0}.
\end{equation}
For $U_0>z$, use $E_{33}=1/2$, $E_{00}=z^2/(2U_0^2)$,
$E_{22}=1/2-z^2/(2U_0^2)$, and $E_{03}=E_{30}=z/(2U_0)$.
They are positive, have $\tr_R E=I_B/2$, and match the dual value.

The two switch points are
\begin{equation}\label{eq:switchpoints}
 r_+=\frac{15+16\sqrt{15}}{241}\in\left(\frac3{10},\frac25\right),\qquad
 r_-=\frac{5+8\sqrt{10}}{41}\in\left(\frac7{10},\frac34\right).
\end{equation}
Substitution into \eqref{eq:pd} gives three intervals. For $0\leq d\leq r_+$,
\begin{equation}\label{eq:binarylow}
 P(d)=\frac{11}{40}+\frac{\sqrt{1-d^2}}5\leq\frac{19}{40}<\frac12.
\end{equation}
For $r_+\leq d\leq r_-$,
\begin{equation}\label{eq:binarymiddle}
 P(d)=\frac{11}{40}
 +\frac{15d-1+16(1-d^2)/(15d-1)}{80}
 +\frac{\sqrt{1-d^2}}{10}.
\end{equation}
The condition $P(d)\leq1/2$ is equivalent to
\begin{equation}\label{eq:middlesquare}
 8\sqrt{1-d^2}\leq\frac{-209d^2+300d-35}{15d-1}.
\end{equation}
The denominator and numerator on the right are positive throughout the larger interval $[3/10,3/4]$. Squaring is therefore legitimate. The resulting slack numerator is
\begin{equation}\label{eq:quartic}
 p(d)=58081d^4-127320d^3+90294d^2-19080d+1161.
\end{equation}
Writing $d=3/10+(9/20)x$, $0\leq x\leq1$, its degree-four Bernstein coefficients are
\begin{equation}\label{eq:bernstein}
 \frac{5962761}{10000},\quad\frac{5531841}{4000},\quad
 \frac{3853197}{1600},\quad\frac{1510029}{640},\quad\frac{590193}{256}.
\end{equation}
Every coefficient is positive, so $p(d)>0$ on the interval. Finally, for $r_-\leq d\leq1$,
\begin{equation}\label{eq:binaryhigh}
 \frac12-P(d)=\frac{(1-d)(295d^2-172d+13)}{20(5d-1)(15d-1)}\geq0.
\end{equation}
The denominator is positive; the quadratic is positive and increasing for $d\geq7/10$. Equality at $d=1$ is the computational sender measurement. Thus the seed binary optimum is $1/2$ on the full continuum.

For $I_4/4$, every mathematical diagonal-filter branch is separable, so its complete payoff is at most $1/2$, attained by the same computational strategy. A fixed binary protocol has payoff affine in its source. Taking its values on these two endpoints bounds its value on every $\sigma_v$ by $1/2$; the common strategy attains it. This source convexity concerns a silent helper and does not assert convexity of a changing-purification helper optimization.

\section{The binary coarse-concurrence formula}\label{app:binaryconcurrence}
We give the full inherited proof of the second row of \eqref{eq:concurrenceprofile}. Write $\sigma=AQA^\dagger$, $0\preceq Q\preceq I$. Since concurrence is convex, $C(\sigma)+C(\rho-\sigma)$ is convex in $Q$; a projective maximizer exists. This extremal argument is valid for two effects. It is not the ternary proof.

First suppose $\rho$ has rank at most three and choose a factor $A$ with at most three columns, padding to three when necessary. The binary effect optimization is then on a three-dimensional factor space. Its nontrivial projective splits are line/plane splits. Choose an adapted orthonormal basis and Takagi-diagonalize the plane compression. Let the magnitudes of the full symmetric matrix's diagonal entries be $(t,\alpha,\beta)$ with $\alpha\geq\beta$. The two conditional concurrences sum to $t+\alpha-\beta$. If $t<\beta$, this is at most $\alpha\leq\lambda_1$. If $t\geq\beta$, the smallest diagonal magnitude is $\beta$, and Thompson's signed-diagonal singular-value inequality gives
\begin{equation}\label{eq:thompson3}
 t+\alpha-\beta\leq\lambda_1+\lambda_2-\lambda_3.
\end{equation}
This is the finite-dimensional inequality of Thompson~\cite{thompson1977}, restated as Theorem~1.2 of Kennedy and Skoufranis~\cite{kennedy2017}. Isolating the first Takagi direction attains the bound. Trivial splits and lower ranks obey the same formula after padding with zeros.

For rank four, take Takagi coordinates $T=\diag(\lambda_1,\lambda_2,\lambda_3,\lambda_4)$ and remove the last term, obtaining $T_0=\diag(\lambda_1,\lambda_2,\lambda_3,0)$. If $U_0,U_1$ are orthonormal bases for a projective split, the block perturbations are
\begin{equation}\label{eq:binaryperturb}
 \Delta_g=\lambda_4(U_g^{\mathsf T}e_4)(U_g^{\mathsf T}e_4)^{\mathsf T},\qquad
 \sum_g\norm{\Delta_g}_*=\lambda_4.
\end{equation}
The Lipschitz bound \eqref{eq:lipschitz} therefore increases the rank-three objective by at most $\lambda_4$. To apply the rank-three result to $T_0$, use the auxiliary factor $A_{\rm aux}=\mathcal M\sqrt{T_0}$, with $\mathcal M$ from \eqref{eq:magic}. Its preconcurrence matrix is $T_0$. Compression to its first three factor coordinates turns the projective split into a valid, possibly unsharp, binary POVM there. Convexity and the rank-three bound already cover these effects. Thus
\begin{equation}\label{eq:binaryconcupper}
 C_2(\rho)\leq\lambda_1+\lambda_2-\lambda_3+\lambda_4.
\end{equation}

An attaining orthogonal split in Takagi coordinates is
\begin{align}
 \mathcal U_0&=\spanop\{e_1,(e_3+i e_4)/\sqrt2\},\nonumber\\
 \mathcal U_1&=\spanop\{e_2,(i e_3+e_4)/\sqrt2\}.\label{eq:binaryconcattainer}
\end{align}
The two symmetric compressions have diagonal entries
$(\lambda_1,(\lambda_3-\lambda_4)/2)$ and
$(\lambda_2,-(\lambda_3-\lambda_4)/2)$.
Their concurrences add to \eqref{eq:binaryconcupper}, proving equality. The $+\lambda_4$ sign is necessary; at $I_4/4$ the value is $1/2$, not zero.

\section{Spectral equality and projective near-optimality}\label{app:rigidity}
For the Bell-spike family with $1/4<q<1$, let $a=q-b>0$ and define
\begin{equation}\label{eq:rankgap}
 \Delta(q)=\frac{q-\sqrt{q^2+b^2}+(2-\sqrt2)b}{2}>0.
\end{equation}
The rank-two calculation behind \eqref{eq:b22} is
\begin{equation}\label{eq:ranktwofull}
 \mathcal N_\rho(P)\leq\frac{\sqrt{(b+at)^2+b^2}+\sqrt{(b+a(1-t))^2+b^2}-2b}{2}.
\end{equation}
This is convex and symmetric in $t$, so its maximum is at $0$ or $1$. Because $q\geq b$,
$\sqrt{q^2+b^2}-q\leq(\sqrt2-1)b$; hence
$\Delta(q)\geq(3-2\sqrt2)b/2>0$.
Also $\Delta(q)<b/2$, and the rank-zero/four deficit exceeds this rank-two gap.

Suppose a \emph{projective} binary helper has complete return at least $(1+q)/2-\eps$, where $0<\eps<\Delta(q)$. It must be a singleton/complement split. If $t$ is the singleton's squared overlap with the dominant Bell vector and $\delta=1-t$, \eqref{eq:b13} implies
\begin{equation}\label{eq:nearineq}
 \frac{b+a\delta-\sqrt{b^2+a^2\delta^2}}2\leq\eps.
\end{equation}
Since $\eps<b/2$, rearranging and squaring positive sides gives the retained estimate
\begin{equation}\label{eq:nearbound}
 1-t\leq\frac{2\eps(b-\eps)}{a(b-2\eps)}.
\end{equation}
At $q=5/8$, the rank gap is $(7-\sqrt{26}-\sqrt2)/16$. The constants deteriorate at the excluded parameter boundaries. Equation~\eqref{eq:nearbound} is not a bound for general approximately optimal unsharp effects or experimental errors. Exact all-effect rigidity in Theorem~\ref{thm:rigidity} is a different statement.

The binary spectral ceiling has an additional equality condition. For any normalized $\psi$, the copied-state problem with $\rho=bI+a\proj\psi$ has binary-helper payoff at most $(1+q)/2$. In the interior, equality forces a singleton aligned with $\psi$. That substate has negativity $qC(\psi)/2$, while its complementary substate, of spectrum $(b,b,b,0)$, has zero maximal negativity by \eqref{eq:spectralN}. Thus equality is possible only if $C(\psi)=1$, that is, $\psi$ is maximally entangled. The Bell protocol proves sufficiency. A physical Bell-input realization additionally requires balanced computational reference populations as in Appendix~\ref{app:preparation}; the abstract spectral upper bound alone does not impose that condition.

%% file: c030_manuscript.bbl
\begin{thebibliography}{23}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Gregoratti and Werner(2003)]{gregoratti2002}
Matteo Gregoratti and Reinhard~F. Werner.
\newblock Quantum lost and found.
\newblock \emph{Journal of Modern Optics}, 50\penalty0 (6--7):\penalty0
  915--933, 2003.
\newblock \doi{10.1080/09500340308234541}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0209025v1}.
\newblock Manuscript version 1, 2002.

\bibitem[Hughston et~al.(1993)Hughston, Jozsa, and Wootters]{hjw1993}
Lane~P. Hughston, Richard Jozsa, and William~K. Wootters.
\newblock A complete classification of quantum ensembles having a given density
  matrix.
\newblock \emph{Physics Letters A}, 183:\penalty0 14--18, 1993.
\newblock \doi{10.1016/0375-9601(93)90880-9}.
\newblock URL \url{https://doi.org/10.1016/0375-9601(93)90880-9}.

\bibitem[Wootters(1998)]{wootters1998}
William~K. Wootters.
\newblock Entanglement of formation of an arbitrary state of two qubits.
\newblock \emph{Physical Review Letters}, 80:\penalty0 2245--2248, 1998.
\newblock \doi{10.1103/PhysRevLett.80.2245}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/9709029v2}.

\bibitem[Laustsen et~al.(2003)Laustsen, Verstraete, and van Enk]{laustsen2003}
Thomas Laustsen, Frank Verstraete, and Steven~J. van Enk.
\newblock Local vs. joint measurements for the entanglement of assistance.
\newblock \emph{Quantum Information and Computation}, 3:\penalty0 64--83, 2003.
\newblock \doi{10.26421/QIC3.1-6}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0206192v2}.

\bibitem[Buscemi et~al.(2005)Buscemi, Chiribella, and D'Ariano]{buscemi2005}
Francesco Buscemi, Giulio Chiribella, and Giacomo~Mauro D'Ariano.
\newblock Inverting quantum decoherence by classical feedback from the
  environment.
\newblock \emph{Physical Review Letters}, 95:\penalty0 090501, 2005.
\newblock \doi{10.1103/PhysRevLett.95.090501}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0504195v5}.

\bibitem[Buscemi and Datta(2013)]{buscemidatta2013}
Francesco Buscemi and Nilanjana Datta.
\newblock General theory of environment-assisted entanglement distillation.
\newblock \emph{IEEE Transactions on Information Theory}, 59\penalty0
  (3):\penalty0 1940--1954, 2013.
\newblock \doi{10.1109/TIT.2012.2227673}.
\newblock URL \url{https://arxiv.org/abs/1009.4464v2}.
\newblock Version 2, 15 March 2013; Section IV and Appendix A.

\bibitem[Badziag et~al.(2000)Badziag, Horodecki, Horodecki, and
  Horodecki]{badziag2000}
Piotr Badziag, Micha{\l} Horodecki, Pawe{\l} Horodecki, and Ryszard Horodecki.
\newblock Local environment can enhance fidelity of quantum teleportation.
\newblock \emph{Physical Review A}, 62:\penalty0 012311, 2000.
\newblock \doi{10.1103/PhysRevA.62.012311}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/9912098v1}.

\bibitem[Fletcher et~al.(2007)Fletcher, Shor, and Win]{fletcher2007}
Andrew~S. Fletcher, Peter~W. Shor, and Moe~Z. Win.
\newblock Optimum quantum error recovery using semidefinite programming.
\newblock \emph{Physical Review A}, 75:\penalty0 012338, 2007.
\newblock \doi{10.1103/PhysRevA.75.012338}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0606035v1}.

\bibitem[K{\"o}nig et~al.(2009)K{\"o}nig, Renner, and Schaffner]{konig2009}
Robert K{\"o}nig, Renato Renner, and Christian Schaffner.
\newblock The operational meaning of min- and max-entropy.
\newblock \emph{IEEE Transactions on Information Theory}, 55\penalty0
  (9):\penalty0 4337--4347, 2009.
\newblock \doi{10.1109/TIT.2009.2025545}.
\newblock URL \url{https://arxiv.org/abs/0807.1338v2}.
\newblock Version 2, revised 2015.

\bibitem[Verstraete and Verschelde(2003)]{verstraete2003}
Frank Verstraete and Henri Verschelde.
\newblock Optimal teleportation with a mixed state of two qubits.
\newblock \emph{Physical Review Letters}, 90:\penalty0 097901, 2003.
\newblock \doi{10.1103/PhysRevLett.90.097901}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0303007v1}.

\bibitem[Shi et~al.(2012)Shi, Sun, Jiang, Yan, and Du]{shi2012}
Mingjun Shi, Chunxiao Sun, Fengjian Jiang, Xinhu Yan, and Jiangfeng Du.
\newblock Optimal measurement for quantum discord of two-qubit states.
\newblock \emph{Physical Review A}, 85:\penalty0 064104, 2012.
\newblock \doi{10.1103/PhysRevA.85.064104}.
\newblock URL \url{https://arxiv.org/abs/1110.6681v1}.

\bibitem[Nguyen and G{\"u}hne(2020)]{nguyen2020}
H.~Chau Nguyen and Otfried G{\"u}hne.
\newblock Some quantum measurements with three outcomes can reveal
  nonclassicality where all two-outcome measurements fail to do so.
\newblock \emph{Physical Review Letters}, 125:\penalty0 230402, 2020.
\newblock \doi{10.1103/PhysRevLett.125.230402}.
\newblock URL \url{https://arxiv.org/abs/2001.03514v2}.

\bibitem[Wall(2026)]{wall2026}
Danny Wall.
\newblock Optimal entanglement recovery from environmental measurements, 2026.
\newblock URL \url{https://zenodo.org/records/22778677}.
\newblock Version 5.4b; repository publication 15 September 2026, modified 29
  September 2026. Full manuscript inspected for this revision.

\bibitem[Memarzadeh et~al.(2011)Memarzadeh, Macchiavello, and
  Mancini]{memarzadeh2011}
Laleh Memarzadeh, Chiara Macchiavello, and Stefano Mancini.
\newblock Recovering quantum information through partial access to the
  environment.
\newblock \emph{New Journal of Physics}, 13\penalty0 (10):\penalty0 103031,
  2011.
\newblock \doi{10.1088/1367-2630/13/10/103031}.
\newblock URL \url{https://arxiv.org/abs/1101.3768v1}.
\newblock Version 1, 19 January 2011.

\bibitem[Gour and Spekkens(2006)]{gourspekkens2006}
Gilad Gour and Robert~W. Spekkens.
\newblock Entanglement of assistance is not a bipartite measure nor a
  tripartite monotone.
\newblock \emph{Physical Review A}, 73:\penalty0 062331, 2006.
\newblock \doi{10.1103/PhysRevA.73.062331}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0512139v3}.
\newblock Version 3, 17 May 2006.

\bibitem[Vidal and Werner(2002)]{vidal2002}
Guifr{\'e} Vidal and Reinhard~F. Werner.
\newblock A computable measure of entanglement.
\newblock \emph{Physical Review A}, 65:\penalty0 032314, 2002.
\newblock \doi{10.1103/PhysRevA.65.032314}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0102117v1}.

\bibitem[Thompson(1977)]{thompson1977}
R.~C. Thompson.
\newblock Singular values, diagonal elements, and convexity.
\newblock \emph{SIAM Journal on Applied Mathematics}, 32\penalty0 (1):\penalty0
  39--63, 1977.
\newblock \doi{10.1137/0132003}.
\newblock URL \url{https://doi.org/10.1137/0132003}.

\bibitem[Kennedy and Skoufranis(2017)]{kennedy2017}
Matthew Kennedy and Paul Skoufranis.
\newblock Thompson's theorem for {II$_1$} factors.
\newblock \emph{Transactions of the American Mathematical Society},
  369\penalty0 (2):\penalty0 1495--1511, 2017.
\newblock \doi{10.1090/tran/6711}.
\newblock URL \url{https://arxiv.org/abs/1407.1564v2}.
\newblock Theorem 1.2 restates R. C. Thompson's finite-dimensional theorem.

\bibitem[D'Ariano et~al.(2005)D'Ariano, Lo~Presti, and Perinotti]{dariano2005}
Giacomo~Mauro D'Ariano, Paoloplacido Lo~Presti, and Paolo Perinotti.
\newblock Classical randomness in quantum measurements.
\newblock \emph{Journal of Physics A: Mathematical and General}, 38:\penalty0
  5979--5991, 2005.
\newblock \doi{10.1088/0305-4470/38/26/010}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0408115v2}.

\bibitem[Brand{\~a}o(2005)]{brandao2005}
Fernando G. S.~L. Brand{\~a}o.
\newblock Quantifying entanglement with witness operators.
\newblock \emph{Physical Review A}, 72:\penalty0 022310, 2005.
\newblock \doi{10.1103/PhysRevA.72.022310}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0503152v10}.
\newblock Version 10, revised 2006; Eq.~(12).

\bibitem[Mirsky(1960)]{mirsky1960}
L.~Mirsky.
\newblock Symmetric gauge functions and unitarily invariant norms.
\newblock \emph{The Quarterly Journal of Mathematics}, 11\penalty0
  (1):\penalty0 50--59, 1960.
\newblock \doi{10.1093/qmath/11.1.50}.
\newblock URL \url{https://doi.org/10.1093/qmath/11.1.50}.

\bibitem[Verstraete et~al.(2002)Verstraete, Audenaert, De~Bie, and
  De~Moor]{verstraete2002spectrum}
Frank Verstraete, Koenraad Audenaert, Tijl De~Bie, and Bart De~Moor.
\newblock Maximally entangled mixed states of two qubits, 2002.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0011110v3}.
\newblock Version 3, 31 January 2002; Theorem 1. The related 2001 journal
  version has a different author list.

\bibitem[Pollock et~al.(2021)Pollock, Wang, and Chitambar]{pollock2021}
Kl{\'e}e Pollock, Ge~Wang, and Eric Chitambar.
\newblock Entanglement of assistance in three-qubit systems.
\newblock \emph{Physical Review A}, 103:\penalty0 032428, 2021.
\newblock \doi{10.1103/PhysRevA.103.032428}.
\newblock URL \url{https://arxiv.org/abs/2010.11431v2}.

\end{thebibliography}
